\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{booktabs,microtype,enumitem,needspace}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage[bottom]{footmisc}
\usepackage[
  backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true
]{biblatex}
\AtBeginBibliography{\raggedright}
\DeclareFieldFormat{eprint:arxiv}{\mbox{\href{https://arxiv.org/abs/#1}{arXiv\addcolon\space\nolinkurl{#1}}}}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdfauthor={Zhenyu Sun},pdftitle={Failure of homotopical pasting for regular 4-polygraphs}}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Cat}{\mathrm{Cat}}
\newcommand{\N}{\mathrm{N}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\HoC}{\operatorname{hocofib}}
\newcommand{\hocolim}{\operatorname*{hocolim}}
\newcommand{\arr}{\Rightarrow}
\newcommand{\eps}{\varepsilon}
\newcommand{\J}{\mathcal J}
\newcommand{\R}{\mathcal R}
\newcommand{\D}{\mathcal D}
\newcommand{\hpo}{\amalg^{h}}
\newcommand{\cc}[1]{\mathbin{\#_{#1}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\mshape}{\mathbf m}
\newcommand{\wt}{\operatorname{wt}}
\definecolor{pair}{RGB}{14,77,122}
\title{Failure of homotopical pasting\\for regular 4-polygraphs}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For each $r\geq3$ we construct a finite regular $4$-polygraph with $r$ top generators. Every proper subpolygraph satisfies homotopical pasting, but attaching the last globe fails to give a homotopy pushout in $(\infty,4)$-categories. Over one pair of parallel $3$-arrows the comparison collapses $S^{r-2}$ to a point. After groupoidification it has homotopy type $*\to S^{r+3}$. The polygraphs arise from torsion-free complexes in the sense of Forest. The obstruction is a cycle of dependencies among pairs of moves. Any two pairs can occur as blocks in one execution order, but no order exposes all the pairs at once.
\end{abstract}

\begingroup
\footnotesize
\tableofcontents
\endgroup
\clearpage
\section{Introduction}

A polygraph builds a free strict category by adjoining generating arrows with prescribed boundaries. When does each of these pushouts also have the universal property of a homotopy pushout in higher categories? For a regular polygraph the two sides of every generator have spherical boundary. This local condition suffices through dimension three. We show that it fails in dimension four, even when just one generator remains to be attached.

Let $G_k$ be the walking $k$-arrow and $\partial G_k$ its boundary, the parallel pair of $(k-1)$-arrows with their common boundary for $k>0$. Put $\partial G_0=\varnothing$. For a $4$-polygraph with top generators indexed by $E$, write $C_J$ for the free strict category on its $3$-skeleton and the generators indexed by $J\subseteq E$. For $I\subseteq J$ consider the canonical comparison
\begin{equation}\label{eq:map}
 \theta_{I,J}:\
 C_I\hpo_{\coprod_{j\in J\setminus I}\partial G_4}
            \coprod_{j\in J\setminus I}G_4
   \longrightarrow C_J
\end{equation}
in $\Cat_{(\infty,4)}$. The target of~\eqref{eq:map} is the strict pushout. We say that a polygraph satisfies \emph{homotopical pasting}, or is a \emph{homotopy polygraph}, if the full attachment at each generating dimension is a homotopy pushout. Write $B$ for groupoidification.

\begin{theorem}\label{thm:result}
For each $r\geq3$ there is a regular $4$-polygraph $P(r)$ with $E=\Z/r\Z$ and generator counts $(3,2r+2,5r,4r,r)$, in increasing dimension, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Every proper subpolygraph is a homotopy polygraph. For $I\subseteq J\subsetneq E$ the comparison $\theta_{I,J}$ is an equivalence, and
\begin{equation*}
                  BC_J\simeq\bigvee_{i\in E\setminus J}S^3\,.
\end{equation*}
\item For every $I\subsetneq E$ the comparison $\theta_{I,E}$ is an equivalence on all lower cells and on all spaces of $4$-arrows over fixed boundaries except one. On that space and after groupoidification the two maps have respective homotopy types
\begin{equation*}
               S^{r-2}\longrightarrow *\qquad\text{and}\qquad
               *\longrightarrow S^{r+3}\,.
\end{equation*}
\end{enumerate}
\end{theorem}

Here a subpolygraph is a subset of generators closed under boundaries. Thus the failure is minimal under inclusion. For $r=3$ there are $(3,8,15,12,3)$ generators. Whichever top generator is attached last, the classifying space changes from $S^3$ to $S^6$. The attaching map of the last globe induces a homotopy equivalence from its boundary to the preceding classifying space, so the homotopy pushout has contractible groupoidification.

\paragraph{Relation to earlier work.}
Chanavat proved pasting for directed complexes with frame-acyclic molecules and for all regular $3$-polygraphs~\cite[Theorem 3.17 and Corollary 3.38]{Chanavat}. These results in flagged categories pass to complete categories since completion preserves colimits. Thus dimension four is the first possible failure for regular polygraphs. Theorem~\ref{thm:result} answers the regular case of~\cite[Comment 3.40]{Chanavat} negatively.

There is a second consequence. The polygraphs $P(r)$ come from torsion-free complexes in the sense of Forest~\cite[§1.7]{Forest}. Hence they give counterexamples to the torsion-free assertion of~\cite[Theorems B and 5.11]{Campion} as stated in arXiv:2311.00200v1. Section~\ref{sec:forest} verifies the axioms and identifies the obstruction in the preorder of atoms. The distinction is between excluding mutual dependence of two blocks and excluding cycles of arbitrary length. We also compute the subdivision poset of the associated molecule. Its classifying space realizes every positive-dimensional sphere as $r$ varies.

The rectangular attachment argument, the truncation test and the sphere arising from a cycle already occur for positive polygraphs in~\cite[§§3--4]{Sun}. The examples there and in~\cite[§6]{Sun} have extra intersections between faces that prevent regularity. Here the first move creates a whole $2$-face and the second consumes it. The two outer diagrams retain different internal edges. This gives spherical sides in Henry's sense~\cite[§2.4]{Henry} for every generator and allows every cycle length $r\geq3$. We compute all lower cuts and identify the attaching spheres as an integral basis, which determines the absolute homotopy types in Theorem~\ref{thm:result}.

\paragraph{How the cycle enters.}
Each $4$-generator changes the sign on the tile created by the first move of a pair and consumed by the second. The first move also supplies a tile to the second move of the next pair. The event order is acyclic. Contracting each pair to a block turns the dependencies between pairs into a directed cycle. If we contract just two pairs, the remaining moves can still be ordered around them. This suffices to commute the two changes by strict interchange and hence to identify all orders of change.

A cut between the two moves of a changed pair would expose the signed tile on a face that must stay fixed. Thus a rectangular subdivision puts both moves in the same layer. An event may share a layer with its predecessor, so the dependencies give weak inequalities between layer numbers. Around the cycle these inequalities force all blocks into a single layer. The remaining cuts separate the changes of sign. Each cut selects a nonempty proper subset of the changes, and compatible cuts form a chain. These chains give the barycentric subdivision of a simplex boundary.

Sections~\ref{sec:tiles} and~\ref{sec:normal} give the construction and normal forms. Section~\ref{sec:rect} computes the cut orders in all four dimensions. Section~\ref{sec:push} uses them to construct the homotopy pushout and determine the truncation level at which targets detect the comparison. Section~\ref{sec:space} computes the attaching maps and gives examples in every higher dimension. Appendix~\ref{sec:euler} provides a direct route from the normal forms to the failure for $r=3$.

\section{A cycle of replacements}\label{sec:tiles}

We build the cycle from two directed paths with common endpoints. The paths specify the order of composition of the $2$-cells. Reading around their perimeter instead gives the adjacency relation used to define the $3$- and $4$-generators.

Write $x\cc k y$ for composition along a $k$-boundary, with $x$ first. We write $\otimes$ or juxtaposition for $\cc0$, and a dot for $\cc1$. Lower cells stand for their iterated identities when necessary.

\subsection{Positions and sectors}

Fix $r\geq3$. Read indices on $Q,V,A,D,c,d,X$ in $E=\Z/r\Z$. The edge indices on $h_j$ are ordinary integers. On the objects $0,1,2$ take the edges
\begin{equation*}
 a,b,c:0\longrightarrow1,\qquad h_0,\ldots,h_{2r-4}:1\longrightarrow2,\qquad p,q:0\longrightarrow2\,.
\end{equation*}
Arrange $2r$ positions on a circle in the order
\begin{equation*}
 Q_0,V_0,Q_1,V_1,\ldots,Q_{r-1},V_{r-1}\,.
\end{equation*}
The order of composition is given by two paths from the split $Q_0:p\arr ah_0$ to the merge $V_1:ch_{2r-4}\arr q$. We call these two positions the poles. Between them the left arm consists of $V_0:a\arr b$ followed by $Q_1:b\arr c$. The right arm traverses the pairs $(V_i,Q_i)$ for $i$ decreasing from $r-1$ to $2$, in that order within each pair. Step $j$ goes from $h_{j-1}$ to $h_j$. Let $T$ be the partial order generated by the two directed paths, including their poles.

A \emph{sector} consists of one, two or three cyclically consecutive positions. Each route between the poles contains at least four positions including its endpoints, so a sector meets at most one pole. It prescribes a $2$-diagram on one arm, a split followed by initial segments of the arms, or final segments followed by a merge. We omit the unused arm for a sector lying on just one arm. At a pole we retain both edges on its two-edge side. Parentheses will mean evaluation in this diagram order, even when positions are listed in cyclic order.

At $Q_i$ take two $2$-generators $Q_i^-$ and $Q_i^+$ with the prescribed boundary. At $V_i$ take just one. Add a single $2$-generator $A_i$ with the outer boundary of $(Q_i,V_i)$ and a single $D_i$ with that of $(V_{i-1},Q_i)$. These new tiles carry no sign. The $3$-generators are
\begin{equation}\label{eq:events}
 c_i^\eps:A_i\arr(Q_i^\eps,V_i),\qquad
 d_i^\eps:(V_{i-1},Q_i^\eps)\arr D_i,\qquad \eps\in\{-,+\}\,.
\end{equation}
In the three-position sector the two events give a $3$-arrow $U_i^\eps$ with successive states
\begin{equation}\label{eq:block}
 (V_{i-1},A_i)\ \xRightarrow{c_i^\eps}\ (V_{i-1},Q_i^\eps,V_i)\
                \xRightarrow{d_i^\eps}\ (D_i,V_i)\,.
\end{equation}
The arrow labels in~\eqref{eq:block} include the context of the untouched tile. The first and last states are independent of the sign. Finally take
\begin{equation*}
 X_i:U_i^-\arr U_i^+\qquad(i\in E)\,.
\end{equation*}
This defines $P(r)$. Its numbers of generators are $3,2r+2,5r,4r,r$, respectively.

\subsection{The six positions}

For $r=3$ put $(h_0,h_1,h_2)=(d,e,f)$. Figure~\ref{fig:fan} shows how the cyclic arrangement gives two directed paths. The table lists all $2$-generators.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$i$ & $Q_i^\eps$ & $V_i$ & $A_i$ & $D_i$\\
\midrule
0 & $p\arr ad$ & $a\arr b$ & $p\arr bd$ & $p\arr ae$\\
1 & $b\arr c$ & $cf\arr q$ & $bf\arr q$ & $a\arr c$\\
2 & $e\arr f$ & $d\arr e$ & $d\arr f$ & $ce\arr q$\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,thick,every node/.style={font=\small},inner sep=3pt]
\node (s) at (0,0) {$Q_0$};
\node (l) at (2.8,1.05) {$V_0$};
\node (k) at (5.6,1.05) {$Q_1$};
\node (u) at (2.8,-1.05) {$V_2$};
\node (v) at (5.6,-1.05) {$Q_2$};
\node (t) at (8.4,0) {$V_1$};
\draw[->] (-1.6,0) --node[above]{$p$} (s);
\draw[->] (s)--node[above]{$a$}(l);
\draw[->] (l)--node[above]{$b$}(k);
\draw[->] (k)--node[above]{$c$}(t);
\draw[->] (s)--node[below]{$d$}(u);
\draw[->] (u)--node[below]{$e$}(v);
\draw[->] (v)--node[below]{$f$}(t);
\draw[->] (t)--node[above]{$q$}(10,0);
\end{tikzpicture}
\caption{The two arms for $r=3$. Each node is a tile position. The two edges leaving $Q_0$ are $a$ and $d$, so the two compressions involving $Q_0$ have targets $bd$ and $ae$. Signs are suppressed.}\label{fig:fan}
\end{figure}

\Needspace{8\baselineskip}
The three pairs of moves in~\eqref{eq:events} have the following boundaries.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$i$ & $c_i^\eps$ & $d_i^\eps$\\
\midrule
0 & $A_0\arr Q_0^\eps\cdot(V_0\otimes d)$ & $Q_0^\eps\cdot(a\otimes V_2)\arr D_0$\\
1 & $A_1\arr(Q_1^\eps\otimes f)\cdot V_1$ & $V_0\cdot Q_1^\eps\arr D_1$\\
2 & $A_2\arr V_2\cdot Q_2^\eps$ & $(c\otimes Q_2^\eps)\cdot V_1\arr D_2$\\
\bottomrule
\end{tabular}
\end{center}
\Needspace{9\baselineskip}
For example, the middle state at the split may be read with either arm first. Interchange identifies the two readings. The rows below give the successive $2$-states of $U_i^\eps$.
\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
$i$ & Initial & Middle & Final\\
\midrule
0 & $A_0\cdot(b\otimes V_2)$ & $Q_0^\eps\cdot(V_0\otimes V_2)$ & $D_0\cdot(V_0\otimes e)$\\
1 & $(V_0\otimes f)\cdot A_1$ & $((V_0\cdot Q_1^\eps)\otimes f)\cdot V_1$ & $(D_1\otimes f)\cdot V_1$\\
2 & $(c\otimes A_2)\cdot V_1$ & $(c\otimes(V_2\cdot Q_2^\eps))\cdot V_1$ & $(c\otimes V_2)\cdot D_2$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Spherical boundaries}

The \emph{actual dimension} of an arrow is its dimension after stripping off iterated identities. A polygraph is \emph{positive} if both sides of each $k$-generator have actual dimension $k-1$ for $k>0$. A plex is the representing shape of a generator, and a polyplex is the corresponding shape of a composite, with occurrences distinguished before labelling. A polyplex of dimension $n$ has \emph{spherical boundary} if, for $0\leq k<n$, its two $k$-faces embed in each $(k+1)$-face and meet precisely in their common boundary. For $k=n-1$ the next face is the polyplex itself. For $k=0$ the endpoints must be disjoint. A positive polygraph is \emph{regular} if all its plexes have spherical boundary~\cite[§§2.4.1--2.4.2]{Henry}.

\begin{lemma}\label{lem:regular}
The polygraph $P(r)$ is regular for every $r\geq3$.
\end{lemma}
\begin{proof}
All the displayed generators have sides of the required dimension. It suffices at each generating plex to check its two side polyplexes~\cite[§2.4.1]{Henry}. Each sector has as outer paths either two distinct parallel edges or a direct edge and a two-edge path. The paths meet only at their endpoints. This proves the assertion for single tiles and for the two-tile sides of~\eqref{eq:events}. A two-tile side has one internal edge and no internal vertex. At a pole the intermediate vertex of the two-edge path is on the boundary.

Thus the shape of $U_i^\eps$ is a polyplex over a regular $3$-skeleton. We use Henry's criterion~\cite[Proposition 2.4.8]{Henry}. Its source must be spherical, and each inner cell of the source must occur as an inner cell of the source of a constituent $3$-plex. Inner means outside both immediate faces.

The source $(V_{i-1},A_i)$ is a spherical two-tile diagram. Its inner cells are the two tiles and the edge between them. The tile $A_i$ is the inner tile of the source of $c_i^\eps$. Splitting it preserves its outer edges. In particular the edge next to $V_{i-1}$ now separates $V_{i-1}$ from $Q_i^\eps$. Both this edge and $V_{i-1}$ are inner cells of the source of $d_i^\eps$. This accounts for every inner cell, including when the sector contains a pole. The criterion applies to both signs, proving the assertion for $X_i$.
\end{proof}

\section{Normal forms in the free category}\label{sec:normal}

A $2$-arrow records which positions are covered together. A $3$-arrow records which tiles split or merge and what signs occur in between. The distinction between the order of these events and the order of changes of sign is the source of the obstruction.

\subsection{Tilings and contexts}

Identify the paths from $0$ to $2$ with the order ideals of $T$. The empty and full ideals give $p$ and $q$. Any other ideal contains the split and the two initial segments ending at the current pair of edges. For paths from $0$ to $1$ or from $1$ to $2$, use the ideals of the corresponding arm without the poles. Write $W$ for the difference of two nested ideals, with its induced order. Every tile advances the ideal by precisely its positions, so a $2$-arrow requires its paths to be ordered by inclusion.

\begin{lemma}\label{lem:tiling}
The $2$-arrows between such paths are exactly the tilings of $W$ by disjoint pairs $A_i,D_i$ and single tiles $Q_i^\eps,V_i$. Any collection of disjoint sectors made of whole tiles can be exhibited simultaneously as slots of a common $2$-dimensional context. With the slots named, this context is unique up to the strict laws.
\end{lemma}
\begin{proof}
Read an expression one generator at a time, using interchange with identities to serialize horizontal products. Each step adds its tile, so the tiles cover $W$ once. Conversely, compress each specified sector to a named tile with its outer paths. A tile meeting the split goes first and one meeting the merge goes last. They are distinct if both occur. What is left consists of two lists in arm order, either of which may be empty. Compose along each list and take their horizontal product. On a single arm only its own list is needed.

The possible serializations of the middle part differ by interleavings. Adjacent steps on separate arms commute by interchange. The same argument applies to named tiles, so expanding them gives the asserted context. Distinct tilings have different generator inventories, since a tile label determines its positions. The strict equations preserve these inventories.
\end{proof}

For each $Q_i\in W$ the tile covering it gives a coordinate in the diamond
\begin{equation*}
                 A_i<Q_i^-,Q_i^+<D_i\,,
\end{equation*}
with the two signs incomparable. A pair is available only if its other position lies in $W$. The combination $A_i,D_{i+1}$ is forbidden because both use $V_i$. These are all the restrictions, since every unclaimed $V_i$ is a single tile. Use the coordinatewise order on tilings. For $u\leq v$ a \emph{jump} is a coordinate with $u_i=A_i$ and $v_i=D_i$.

\subsection{Events and changes}

Write $C_J$ for the free strict category on the lower skeleton and the $X_i$ with $i\in J$. We omit signs from $c_i,d_i$ when recording the order of events.

\begin{proposition}\label{prop:normal}
For tilings $u,v$ of $W$ the category of $3$-arrows $u\arr v$ and $4$-arrows between them is empty unless $u\leq v$. For $u\leq v$ it is the product, over the jumps $i$, of
\begin{equation*}
 \begin{cases}
   (-\longrightarrow +) & i\in J,\\
   \{-,+\}_{\mathrm{disc}} & i\notin J\,.
 \end{cases}
\end{equation*}
The events of a $3$-arrow are the steps through the diamonds with the chosen signs. Their serializations are exactly the linear extensions of the relations
\begin{equation}\label{eq:flow}
                    c_i<d_i,\qquad c_i<d_{i+1}
\end{equation}
for which both events occur.
\end{proposition}
\begin{proof}
For $k$-arrows $x,y$ and $j<k-1$, interchange gives
\begin{equation*}
 x\cc j y=(x\cc j s_{k-1}y)\cc{k-1}(t_{k-1}x\cc j y)\,,
\end{equation*}
where $s_\ell,t_\ell$ denote source and target in dimension $\ell$. Iteration writes a composite as a sequence of individual generators in lower-dimensional contexts.

\emph{The event order.} A split $c_i$ releases a signed $Q_i$ and $V_i$. A merge $d_i$ consumes a signed $Q_i$ and $V_{i-1}$. Thus the coordinates increase and the only free signs are at jumps. The two outputs of $c_i$ give~\eqref{eq:flow}. Conversely, a pending split always has its $A_i$. For a pending merge, its signed tile is present once its own split, if needed, has occurred. Its other input $V_{i-1}$ is then available as soon as any required split $c_{i-1}$ has occurred. A permanent claim on this position would contradict the final tiling. Hence every linear extension can be executed.

Two incomparable events that are enabled together use disjoint sectors. By Lemma~\ref{lem:tiling} they can be placed in one context, and interchange swaps them. Any two linear extensions are connected by these swaps, as one sees by moving the first element of the desired order to the front and continuing inductively. Distinct choices of signs change the inventory of $3$-generators. This proves the description of the objects.

\emph{Exposing a change.} Mark some jumps and require $c_i,d_i$ to occur consecutively, in that order, at each marked jump. Contract each such pair to a block in~\eqref{eq:flow} and remove its internal edge. Each uncontracted split is a source and each uncontracted merge a sink. A cycle would therefore have to use only blocks, following the successor $i\mapsto i+1$. It occurs exactly when every index in $E$ is marked. In particular any one or two jumps can be exposed together, since $r\geq3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},thick]
\foreach \i in {0,1,2}{
  \node (c\i) at (2.25*\i,1.05) {$c_{\i}$};
  \node (d\i) at (2.25*\i,-1.05) {$d_{\i}$};
  \draw[->,pair,very thick] (c\i)--node[left]{$Q_{\i}$}(d\i);
}
\draw[->] (c0)--node[pos=.32,above right]{$V_0$}(d1);
\draw[->] (c1)--node[pos=.32,above right]{$V_1$}(d2);
\draw[->,rounded corners=8pt] (c2.east)--(5.45,1.05)--(5.45,-1.85)--node[below]{$V_2$}(0,-1.85)--(d0.south);
\node at (6.93,-.12) {$\Longrightarrow$};
\node (b0) at (9.9,1.05) {$[c_0]$};
\node (b1) at (11.65,-1.15) {$[c_1]$};
\node (b2) at (8.15,-1.15) {$[c_2]$};
\draw[->] (b0)--node[right]{$V_0$}(b1);
\draw[->] (b1)--node[below]{$V_1$}(b2);
\draw[->] (b2)--node[left]{$V_2$}(b0);
\end{tikzpicture}
\caption{The six events for the transition from all $A$ to all $D$ at $r=3$. An edge records the tile passed from a split to a merge. Contracting the three vertical pairs gives the cycle on the right. Contracting just two leaves an acyclic graph.}\label{fig:cycle}
\end{figure}

If $c_i,d_i$ are consecutive, $V_{i-1}$ must be available before $c_i$ since $d_i$ uses it and $c_i$ leaves it unchanged. Thus $V_{i-1}$ and $A_i$ occupy one three-position slot, with the three states in~\eqref{eq:block}. If its sign is negative and $i\in J$, insert $X_i$ there. This describes every occurrence of a single change. Indeed, a $4$-arrow containing exactly one occurrence of a $4$-generator can be written
\begin{equation*}
                 \alpha\cc2 C[X_i]\cc2\beta\,,
\end{equation*}
where $\alpha,\beta$ are identities on $3$-arrows and $C$ uses $\cc0,\cc1$ with identities on $2$-arrows. To see this, induct outwards from the occurrence. A composition at level two enlarges the prefix or suffix. At level $j<2$ write the other factor, an identity on a $3$-arrow $b$, as $s_2b\cc2 s_2b\cc2 b$. Interchange places its middle identity in $C$ and its action in the suffix, on either side of the product. Compositions at level three with identities disappear. Compressing the sector of $X_i$ to a named slot now gives the context of Lemma~\ref{lem:tiling}. Its uniqueness uses only the strict laws for $\cc0$ and $\cc1$ with the named slot. The same equalities hold after substituting a higher arrow with that outer boundary and taking identities on the other tiles.

The change is independent of its exposure. In the order with one contracted block, swaps away from the block give the same $3$-arrows as before. Any other event touching the block at $V_{i-1}$ or $V_i$ is ordered with it, and both events at $Q_i$ are already inside. Thus a swap across the block uses disjoint sets of positions and follows by interchange with the identity $4$-cell on the other event.

\emph{Commutation.} Expose two jumps together and label both blocks in the same $\cc2$-composite. Interchange with $\cc3$ gives both orders of the two changes. The preceding uniqueness identifies all four sides of this square, even if the sectors use a common tile at successive times. Every $4$-arrow serializes into changes, and no sign can change twice. The endpoints determine the changed coordinates, so these squares prove the product formula.
\end{proof}

\subsection{The total using every change}\label{rem:obstruction}

A $4$-arrow using all $X_i$ must start with the all-$A$ tiling and finish with the all-$D$ tiling at dimension two. This forces $W=T$ and the outer paths $p,q$. Let $a^-$ and $a^+$ denote the $3$-arrows with all signs negative and all signs positive. Proposition~\ref{prop:normal} gives a unique $4$-arrow
\begin{equation}\label{eq:w}
                       w:a^-\arr a^+\,.
\end{equation}
For $r=3$ its $2$-source and $2$-target are $A_0\cdot(b\otimes A_2)\cdot A_1$ and $D_0\cdot(D_1\otimes e)\cdot D_2$. For example, the order
\begin{equation*}
           c_2,\quad\underbrace{c_0,d_0}_{\text{block }0},\quad
           \underbrace{c_1,d_1}_{\text{block }1},\quad d_2
\end{equation*}
exposes blocks $0$ and $1$ while separating the two events at $2$. Figure~\ref{fig:cycle} explains why the six orders of change give one strict arrow although no serialization of $a^-$ exposes all three blocks.

\begin{proposition}\label{prop:shape}
The polygraph $P(r)$ with its arrow $w$ is a regular polyplex. This polyplex does not have spherical boundary.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:regular} the occurrence polyplex $\widehat w$ is regular. Consider its canonical labelling $\widehat w\to P(r)$. To see that it is bijective on generators, use the decomposition of~\cite[Propositions 2.4.5 and 2.4.7]{Henry}. In a regular $k$-polyplex the cells below dimension $k$ consist of the source and the inner cells of the targets of its constituent $k$-plexes, disjointly. Each constituent plex embeds. We apply this description at three successive dimensions.

The all-$A$ diagram has one split, one merge and the intervening arm segments. It uses the three vertices, $p,q$, the $r$ edges at the interfaces $V_{i-1}\mid Q_i$, and the $r$ tiles $A_i$, each once. The split creates the intermediate vertex. The interface edges are $b$ and the $h_j$ of even index. In $a^-$ each $c_i^-$ contributes the new tiles $Q_i^-,V_i$ and the edge at $Q_i\mid V_i$. These new edges are $a,c$ and the $h_j$ of odd index. Each $d_i^-$ contributes $D_i$. The $3$-generators in this list each occur once.

Finally each $X_i$ occurs once in $w$. The inner cells of its target $U_i^+$ are $c_i^+,d_i^+$ and $Q_i^+$. The two internal edges of the three-position diagram lie one on each of the outer $2$-states, and there is no further vertex. This exhausts the generators with no repeated labels. The labelling is therefore an isomorphism. Both $2$-faces embed by~\cite[Proposition 2.4.3 and Corollary 2.4.4]{Henry}. They share the vertex $1$, which belongs to neither $p$ nor $q$. This violates the intersection condition in dimension two.
\end{proof}

\section{Rectangular presentations}\label{sec:rect}

We now determine all subdivisions of an arrow in the iterated nerve. The cut positions in each direction form a chain of ideals. The important distinction is that events in a layer may be performed successively within it. A dependency therefore gives a weak inequality between layer numbers. Around a directed cycle the layer numbers must all agree.

\subsection{The orders of the cuts}

For $1\leq d\leq4$ work in the free strict $d$-category at stage $d$, allowing a subset $J$ at the top when $d=4$. Its iterated nerve $\N$ is the $d$-fold simplicial set obtained recursively by taking strings of objects with labels in the nerves of the successive hom categories. We number the axes from $0$ to $d-1$ according to the compositions $\cc k$. A \emph{rectangle} of shape $\mshape$ is a section on $Y_{\mshape}=\boxtimes_{k=0}^{d-1}\Delta[m_k]$. Its total is the arrow obtained by selecting the two endpoints on every axis, repeating the vertex on an axis of length zero.

A rectangle is \emph{reduced} if it is nondegenerate in every direction. Each section has a unique reduction by the simplicial degeneracy lemma applied in each variable. We call a coordinate map \emph{active} if it preserves both endpoints, and use the same word for a tuple of such maps. For a total $z$ of actual dimension $d$, all widths are positive. Its \emph{proper presentations} are the reduced rectangles of total $z$ other than the box of shape $\one=(1,\ldots,1)$. An arrow between presentations is an active coordinatewise injection exhibiting the first as a restriction of the second. As in~\cite[§3]{Sun}, write
\begin{equation*}
          \R^\circ(z)\quad\text{for this category},\qquad
          \D(z)=|N\R^\circ(z)|\quad\text{for its classifying space}\,.
\end{equation*}

For $d\geq2$ let $W$ be the position interval of $z$ and let $u,v$ be its two $2$-faces, both equal to $z$ when $d=2$. For $d\geq3$ write $L$ for the set of events from $u$ to $v$, ignoring signs. Let $F$ be the set of changes of $z$, empty for $d<4$. Define the following nonempty posets $B_k$ for $k<d$. In making identifications, take the preorder generated by the indicated relations and then identify any two elements comparable in both directions.
\begin{description}[leftmargin=3.3em,labelwidth=2.4em]
\item[$B_0$] For $d=1$ take the chain of edges of the path. For $d\geq2$ take a two-element chain if the endpoints are $0,2$ and $W$ contains neither pole. Otherwise take a singleton.
\item[$B_1$] In $W$ identify the two positions of each pair $A_i$ or $D_i$ occurring in either $u$ or $v$.
\item[$B_2$] In $L$ with order~\eqref{eq:flow} identify $c_i$ with $d_i$ for each $i\in F$.
\item[$B_3$] Take the discrete set $F$.
\end{description}
For a nonempty finite poset $B$ let $\J(B)$ be the simplicial complex of chains of nonempty proper order ideals of $B$. It includes the empty face. For a singleton it consists of that face alone, the unit for simplicial join.

\begin{proposition}\label{prop:join}
Reduced rectangles of total $z$ and shape $\mshape$ correspond to independent weakly order-preserving surjections $B_k\to\{1,\ldots,m_k\}$ for $0\leq k<d$. The category $\R^\circ(z)$ is the poset of nonempty faces of
\begin{equation}\label{eq:join}
                 \J(B_0)*\cdots *\J(B_{d-1})\,,
\end{equation}
ordered by inclusion.
\end{proposition}
\begin{proof}
First read the layers of a rectangle. For $d=1$ this amounts to cutting the edge string. For $d\geq2$ we describe only the axes $k<d$. A cut on axis zero splits the outer path. In higher dimensions it must be common to both paths and respected by the entire diagram. The only possible intermediate object is $1$. It is available exactly when both paths have two edges, so neither pole occurs. In this case no tile or move crosses from one arm to the other. This gives $B_0$, including the possibility of an identity on an entire arm.

Cuts on axis one are intermediate paths. They give ideals in $W$, with the two arm segments taken separately when there are two columns. A given cut is fixed through the higher directions. It cannot separate the positions of any tile of $u$ or $v$. These restrictions suffice for all intermediate tilings, since an $A_i$ can only disappear and a $D_i$ can only appear. Thus the position layers factor through $B_1$.

On axis two the cuts give intermediate tilings. Every event occurs in one layer, with the dependencies~\eqref{eq:flow} respected weakly. A change preserves the names of the events in each layer. The two events of a changed jump belong to the same layer, since the change takes place inside an elementary box with fixed input and output tilings. Equivalently, cutting between the two would put a signed tile on a face that must stay fixed. This gives $B_2$. Finally each change belongs to one layer on axis three. The product description in Proposition~\ref{prop:normal} imposes no further order.

Conversely, choose the layer assignments. Cut the columns if indicated and take the successive ideals of positions within them. Every event lies wholly in one position layer, since its pair occurs in $u$ or $v$. The two events of a jump share $Q_i$, so they lie in the same position layer. Events related across $V_i$ likewise lie in a common layer.

In each resulting interval let $L_{\leq j}$ be the events in the first $j$ event layers and $F_{\leq k}$ the changes in the first $k$ layers of the last axis. The ideal $L_{\leq j}$ is executable and determines the tiling at that cut. Each changed jump lies entirely inside the ideal or entirely outside it, so the tiling is independent of $k$. Between successive tilings take the events $L_{\leq j}\setminus L_{\leq j-1}$ with the signs obtained after $F_{\leq k}$. This specifies the $3$-face at $k$. Two consecutive such faces bound a unique $4$-arrow by Proposition~\ref{prop:normal}, changing just the assigned signs in this interval and event layer. In particular, several changes in one box need no simultaneous exposure as consecutive blocks. Empty local lists give identities. The common cut data agree on adjacent boxes, so the strict Segal maps assemble a unique rectangle. In dimensions below four the construction stops with the prescribed signs, tiling or path, respectively.

An unused layer on a whole axis is precisely a degeneracy, although it may be unused in individual columns. Hence the layer maps must be surjective. A weakly monotone surjection onto $m_k$ levels is specified by its chain of $m_k-1$ nonempty proper initial ideals. Deleting a cut merges consecutive layers by union, which composes exactly the boxes just constructed. Thus active injections preserve reduction, and the retained ideals determine the injection uniquely. The tuple of empty chains gives the unit box. Removing it gives the stated face poset.
\end{proof}

\subsection{The unique exceptional arrow}\label{sec:proof}

\begin{lemma}\label{lem:bad}
A generator has no proper presentation. Every other arrow of actual dimension $d$ has contractible $\D(z)$, with the single exception of $w$ in dimension four, for which $\D(w)\simeq S^{r-2}$.
\end{lemma}
\begin{proof}
If $B$ has a strict comparison, choose a minimal element $x$ with a strict successor. On nonempty proper ideals the map $I\mapsto I\cup\{x\}$ stays proper, since $B\setminus\{x\}$ is not an ideal. This map dominates the identity and has image with least element $\{x\}$. The resulting order homotopies contract $\J(B)$. For a discrete $m$-element poset, $\J(B)$ is the barycentric subdivision of the boundary of an $(m-1)$-simplex. It therefore suffices to classify the cases in which every $B_k$ is an antichain.

A path then consists of one edge. Suppose $d\geq2$ and $F\ne E$. If $B_2$ occurs, contracting the changed pairs produces no cycle by the block argument of Proposition~\ref{prop:normal}. Consequently every dependency must be internal to one contracted pair. Every jump is changed and no dependency $c_i<d_{i+1}$ occurs.

The identifications defining $B_1$ now join disjoint sectors. Indeed, a fixed pair cannot meet a move. Two different pairs meeting at $Q_i$ give a jump and hence one changed triple. An overlap at $V_i$ would give the excluded dependency $c_i<d_{i+1}$. In dimension two there are simply the tiles of one tiling. In all cases the sectors have size at most three.

Contracting these sectors creates no directed cycle. A sector on one arm shortens that chain, while a sector at a pole absorbs only initial or only final segments. No sector meets both poles. Moreover $W$ is connected in its undirected comparability graph, since disconnected intervals use both arms without a pole and would give a comparison in $B_0$. Thus the quotient is connected. As an antichain it must consist of one sector. With no exterior whisker allowed by $B_0$, this is a single tile for $d=2$, a single event for $d=3$, or a single changed triple for $d=4$. These are exactly the generators, each of whose cut orders is a singleton.

If $F=E$, the total is $w$ by~\eqref{eq:w}. Both poles occur, and the all-$A$ and all-$D$ pairs together identify every adjacent pair in $B_1$. In $B_2$ one has
\begin{equation*}
                [c_0]\leq[c_1]\leq\cdots\leq[c_{r-1}]\leq[c_0]\,.
\end{equation*}
The first three orders are therefore singletons. Only $B_3=E$ contributes to~\eqref{eq:join}. The nerve of the nonempty face poset subdivides this complex once more, preserving its homotopy type.
\end{proof}

For $r=3$, the nonempty proper subsets of $E$ give three singletons and three pairs. Their inclusion graph is a hexagon. Its edges encode the six possible orders of the changes. The nerve of $\R^\circ(w)$ subdivides this hexagon once more. We will find this circle in the space of $4$-arrows with the boundary of $w$.

\begin{corollary}\label{cor:euler}
For any $J\subseteq E$ the Euler characteristic is
\begin{equation}\label{eq:general-euler}
          \chi(BC_J)=1-r+|J|+(-1)^{r+3}\mathbf 1_{\{J=E\}}\,.
\end{equation}
In particular, adjoining the last generator changes it by two for odd $r$ and by zero for even $r$.
\end{corollary}
\begin{proof}
Filter the iterated realization by total degree. Uniqueness of reduction gives one product of simplices attached along its boundary for each reduced rectangle, hence one cell of dimension $\sum_k m_k$. Globularity forces all widths after a zero width to vanish. If precisely the first $d>0$ widths are positive, the last positive axis has a nonidentity $d$-entry. Its generator count survives composition, so the total has dimension $d$. Dropping the trailing zeros identifies this rectangle with one in the $d$-stage nerve. By Proposition~\ref{prop:join} there are finitely many cells, and the contribution of an arrow of actual dimension $d>0$ is
\begin{equation*}
          (-1)^d\sum_{\sigma}(-1)^{|\sigma|}\,,
\end{equation*}
where $\sigma$ runs over the faces of~\eqref{eq:join}, including the empty face, and $|\sigma|$ counts vertices. This is $(-1)^d$ for a generator and zero for a contractible complex. The exceptional contribution is $(-1)^4(-1)^{r-1}$. Adding the three objects and the alternating generator counts gives~\eqref{eq:general-euler}.
\end{proof}

\section{The homotopy pushout}\label{sec:push}

The strict nerve identifies all presentations of an arrow with the same total when we restrict to the endpoints. We shall first impose composition by gluing the subdivided rectangles along their outer faces. Over the unsubdivided arrow this leaves the space of its proper presentations. Since $w$ cannot occur inside any larger reduced rectangle, we can read off the homotopy pushout itself.

\subsection{Attaching one total}

We work in space-valued presheaves on $\Delta^d$ and take all colimits and limits in the homotopy sense. We use the localization to complete $d$-fold Segal spaces~\cite[Definition 14.1 and Lemma 14.2]{BSP}. To compare with the $\Theta_d$ model, set $\delta_1=\mathrm{id}$ and
\[
 \delta_d([m],\mathbf n)=[m](\delta_{d-1}\mathbf n,\ldots,\delta_{d-1}\mathbf n)
\]
with $m$ copies. The recursive description of strings gives $\N C=\delta_d^*\N_{\Theta_d}C$. Restriction induces the equivalence of complete models~\cite[Theorem 14.6 and Corollary 14.7]{BSP}. Thus a colimit comparison in the flagged model of~\cite[Definition 3.10]{Chanavat} gives the indicated comparison after completion. The strict nerves here satisfy the Segal conditions and globularity. They are complete because each nonidentity strictly advances the vertex, path ideal, tiling or tuple of signs, respectively. In particular there are no nonidentity equivalences. Realization computes groupoidification, since a constant space is local and realization is left adjoint to the constant diagram functor.

We give the part of the rectangular attachment argument of~\cite[§§3.1--3.4]{Sun} that we need. In a fixed dimension $d$, let $X$ be the strict nerve after adjoining a collection of $d$-generators. Let $K$ be the presheaf obtained by attaching their nerves $\N G_d$ along $\N\partial G_d$ to the old nerve. The old and new categories have the same $(d-1)$-skeleton. The construction of $K$ computes the presheaf homotopy pushout since the boundary inclusions into the globes are monomorphisms. The only new sections of each globe are its top box and its degeneracies. They embed in $X$ by uniqueness of reduction and Lemma~\ref{lem:bad}. Localization of $K\to X$ is the comparison for the attachment.

We will also use this argument on \emph{subpolygraphs}, meaning subsets of the given generators closed under taking the generators in their boundaries. The support of an expression consists of its generators together with the supports of their faces. A composite has the union of the supports of its factors. Associativity and interchange preserve this union, and an inserted identity on a composable face adds nothing. Thus any expression for an arrow of a subpolygraph uses only its generators, and every derivation of equality stays inside. It follows that the free category embeds. Compare the lifting of decompositions in~\cite[Lemma 2.2.8]{Henry}. Since the total of a rectangle of positive widths is a composite of its elementary boxes, all presentations of an arrow in a subpolygraph also lie in it. In particular each total missing from $K$ has dimension $d$ and uses a new generator.

Filter $X$ from $K$ by adjoining all sections with a given missing total $z$ at once. For the order, let $n_k(b)$ count the occurrences of $k$-generators in a $k$-arrow, and use the lexicographic weight
\begin{equation*}
      \wt(b)=\bigl(n_k(s_k b)\bigr)_{k=d,d-1,\ldots,1}\,,\qquad s_d b=b\,.
\end{equation*}
At a composition $\cc i$ the entries above dimension $i$ add. The actual dimension of a composite is the maximum of the factor dimensions, by additivity at the highest dimension present. Thus composition of two nonunits at level $i$ strictly increases the weight relative to each factor. Taking a face never increases weight and decreases it whenever the dimension drops.

In a reduced rectangle of full-dimensional total, an entire layer on axis $i$ has dimension greater than $i$. Otherwise all its elementary boxes would be identities at that level, and the strict Segal maps would exhibit a degeneracy. Removing an exterior layer while retaining another on that axis therefore lowers weight. Further restrictions cannot increase it. A restriction to a vertex lowers dimension if the full-dimensional total has survived up to that step. Consequently every proper consecutive subbox has smaller weight. An arbitrary restriction has the total of the smallest consecutive box containing its image. After reduction, it hence preserves the total or decreases the weight. This makes the successive stages subpresheaves.

For $m>0$ let $E_m\subseteq\Delta[m]$ be the union of the two faces omitting the first or the last vertex. Let $E_{\mshape}\subseteq Y_{\mshape}$ be the union obtained by replacing at least one factor by $E_{m_k}$. Its complement consists of the active maps. Write $Y=Y_{\one}$ and $\partial Y=E_{\one}$.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:attach}
Let $M$ be the stage before $z$, and $M[z]$ the stage after it. There is a factorization $M\to H_z\to M[z]$ with first map a Segal equivalence. Over a section of $M[z]$ the second map has contractible fibre except over the unit box of $z$ and its degeneracies, where the fibre is $\D(z)$. Moreover there is a homotopy pushout
\begin{equation}\label{eq:corner}
\begin{tikzcd}[column sep=large]
 \partial Y\hpo_{\partial Y\times\D(z)}(Y\times\D(z))
       \arrow[r]\arrow[d] & H_z\arrow[d]\\
 Y\arrow[r,"z"'] & M[z]\,.
\end{tikzcd}
\end{equation}
\end{lemma}
\begin{proof}
If some $m_k\geq2$, the inclusion $E_{\mshape}\to Y_{\mshape}$ induces an equivalence on mapping into objects satisfying the Segal conditions. In that variable, two strings of length $m_k-1$ glued along their common substring recover a string of length $m_k$. This works after external product with any representable on the other variables, hence with any presheaf there by colimits. Apply it to the remaining product and to its union of outer faces, then glue. These unions along monomorphisms compute homotopy pushouts.

With $R=\R^\circ(z)$ and $\mshape(u)$ the shape of $u$, put
\begin{equation}\label{eq:intermediate}
 H_z=M\hpo_{\hocolim_{u\in R}E_{\mshape(u)}}\hocolim_{u\in R}Y_{\mshape(u)}\,.
\end{equation}
Active injections preserve omission of endpoints, and the outer faces map into $M$ by the weight argument. Every proper presentation has a width at least two. The preceding paragraph proves that $M\to H_z$ is a Segal equivalence.

At a fixed test shape the target $M[z]$ is discrete, so we can compute~\eqref{eq:intermediate} separately over each label. Over an old section all representatives in the right-hand colimit already occur in the outer faces. This leaves a contractible fibre. Over a section $x$ of total $z$ the fibre is the classifying space of factorizations $x=u\alpha$ with $u\in R$ and $\alpha$ active. Indeed, a simplex of the simplicial replacement is a map into one presentation followed by a chain of refinements, with that composite label.

Factor $\alpha$ as a surjection followed by an injection. By Proposition~\ref{prop:join}, active injections between positive widths coarsen a reduced rectangle by deleting cuts and keep it reduced. Thus the surjection is exactly the degeneracy of $x$. If its reduction is proper, that reduction is initial in the factorization category. Otherwise the injection must select just the endpoints of $u$, and the category is $R$. Restrictions between degeneracies of the unit box act by the identity on this copy of $\D(z)$.

Endpoint selection in every proper presentation gives $Y\times\D(z)\to H_z$. On the boundary this factors through $\partial Y\to M$, giving the top map of~\eqref{eq:corner}. The left map is an equivalence over the outer faces. The sections of $Y$ outside $\partial Y$ map bijectively to the degeneracies of $z$, including $z$ itself. Over each of them the top map identifies the two copies of $\D(z)$. Thus the pushout replaces precisely $\D(z)$ by a point, as required.
\end{proof}

If $\D(z)$ is contractible, $M\to M[z]$ is a Segal equivalence. This proves all lower-stage comparisons by Lemma~\ref{lem:bad}, with the object stage just a coproduct of points. A lower stage can be viewed in a higher ambient dimension by adding constant final variables. This operation is left adjoint to evaluation at degree zero in those variables, and both operations preserve the corresponding complete Segal objects.

Every generator of $P(r)$ lies in the support of $w$, by Proposition~\ref{prop:shape}. In fact every lower generator lies in the iterated boundaries of the $X_i$, by~\eqref{eq:events}--\eqref{eq:block}. Thus a proper subpolygraph omits some $X_i$, and its top-stage comparisons also follow from the lemma. For $I\subsetneq E$ and $J=E$, precisely one exceptional step remains. The total $w$ comes last because it alone uses $r$ changes.

\subsection{The exceptional space of arrows}

Let $H=H_w$ at this last step, so $M[w]=X=\N C_E$. The composite $K\to H$ is a Segal equivalence. To identify $H$ with the homotopy pushout, it remains to check locality.

\begin{proposition}\label{prop:source}
The presheaf $H$ is a complete four-fold Segal space. The map $H\to X$ models $\theta_{I,E}$ for every $I\subsetneq E$. On the space of $4$-arrows from $a^-$ to $a^+$ it is the map $S^{r-2}\to *$, up to equivalence. On all other fixed parallel $3$-boundaries it is an equivalence.
\end{proposition}
\begin{proof}
A unit subbox labelled $w$ in any section of $X$ must remain a unit subbox after reduction, since collapsing any of its directions would lower its dimension. By strict decrease of weight on proper subboxes and maximality of $w$, the reduced section must be the unit box of $w$. Conversely, a degeneracy of this box has exactly one unit subbox labelled $w$, located at the unique step where each of the four surjections to $[1]$ changes value.

To check the Segal map on any one axis, decompose the shape into unit-width slabs along that axis. The overlaps have a zero width and hence contractible fibres over their labels. Over a section of $X$ the Segal limit of $H$ therefore has contractible fibre unless one slab is a degeneracy of $w$. By the unit subbox observation this happens precisely for a degeneracy of $w$ in the whole shape and then in exactly one slab. Restriction to that slab acts by the identity on $\D(w)$ by Lemma~\ref{lem:attach}. The Segal maps are equivalences in every case.

On shapes with a zero width the map to $X$ is an equivalence, giving globularity. An equivalence in any of the simplicial directions must project to an equivalence in $X$, hence to an identity layer. Such layers have contractible fibres and are represented by degeneracies. This proves completeness. The boundary data are unchanged, and $w$ is the only arrow between the indicated $3$-arrows by Proposition~\ref{prop:normal}. The fibre description and Lemma~\ref{lem:bad} give the result.
\end{proof}

\subsection{Detection by truncated targets}\label{sec:tests}

For $t\geq0$, call a target $Y'$ \emph{locally $t$-truncated in dimension four} if its spaces of $4$-arrows over all fixed parallel $3$-boundaries are $t$-types. We impose no separate truncation hypothesis on the object space. The next statement specializes the truncated test of~\cite[§3.3]{Sun}. Here the exceptional arrow is maximal, which gives an explicit detecting target.

\begin{corollary}\label{cor:tests}
For $I\subsetneq E$, precomposition with $\theta_{I,E}$ induces an equivalence of mapping spaces into every such target if and only if $t<r-2$.
\end{corollary}
\begin{proof}
Fix a boundary in $\Map(\partial Y,Y')$. The fibre $A$ of $\Map(Y,Y')\to\Map(\partial Y,Y')$ there is a fixed-boundary space of $4$-arrows. Indeed, writing $Y_d=\Delta[1]^{\boxtimes d}$, we have
\[
 \partial Y_d=(\partial\Delta[1]\boxtimes Y_{d-1})\cup
                    (\Delta[1]\boxtimes\partial Y_{d-1})\qquad(d>1).
\]
This union is a homotopy pushout over the intersection. By globularity a map on the first part amounts to two objects $x,y$. Taking the homotopy fibre there leaves $\Map(\partial Y_{d-1},\operatorname{Hom}(x,y))$ for the boundary and $\Map(Y_{d-1},\operatorname{Hom}(x,y))$ for the box. Iteration reduces to fixing the endpoints of a $1$-arrow.

Mapping the left side of~\eqref{eq:corner} into $Y'$ gives on this fibre the constant-map morphism
\begin{equation*}
                   A\longrightarrow\Map(S^{r-2},A)\,.
\end{equation*}
It is an equivalence for a $t$-type $A$ if $t<r-2$, since the $t$-truncation of $S^{r-2}$ is contractible. This includes $A=\varnothing$. The pushout proves sufficiency.

Put $s=r-2$ and apply $\tau_{\leq s}$ to $H$ objectwise. Over each discrete label of $X$ this just truncates the fibre. The proof of Proposition~\ref{prop:source} applies verbatim with the single exceptional fibre replaced by $\tau_{\leq s}S^s$. In particular the result is a complete four-fold Segal space and its fixed-boundary spaces are $s$-types. Surjectivity on components of the proposed mapping-space equivalence would force the truncation map from $H$ to factor up to homotopy through $X$. Its restriction to the component over $w$ would then be nullhomotopic. On that component it is the truncation unit $S^s\to\tau_{\leq s}S^s$, inducing an isomorphism on $\pi_s\cong\Z$. This is impossible. The same target works for every $t\geq s$.
\end{proof}

\section{Classifying spaces}\label{sec:space}

The preceding calculation takes place over one fixed boundary. To find what remains after making all arrows invertible, we first compute the effect of the generating globes alone. Each attaches along a different sphere in the classifying space of the $3$-skeleton.

\subsection{The attaching maps}

Let $K_J$ be the nerve of the $3$-stage with the generating $4$-globes indexed by $J$ attached as presheaves. For proper $J$ the map $|K_J|\to BC_J$ is an equivalence by Lemmas~\ref{lem:bad} and~\ref{lem:attach}. For $I\subsetneq E$ the realization of the source of $\theta_{I,E}$ is equivalent to $|K_E|$, by first attaching the globes in $I$ and then the remaining ones. This uses that groupoidification preserves colimits.

\begin{proposition}\label{cor:types}
The $r$ boundary maps $|{\N\partial G_4}|\to BC_\varnothing$ of the $X_i$ induce, after choosing paths to a common basepoint, a homotopy equivalence
\begin{equation*}
                     \bigvee_{i\in E}S^3\longrightarrow BC_\varnothing\,.
\end{equation*}
Consequently $|K_J|\simeq\bigvee_{i\notin J}S^3$ for every $J\subseteq E$. Under these identifications the inclusions correspond to collapsing the summands indexed by the added generators.
\end{proposition}
\begin{proof}
The realization of the walking $k$-arrow with its boundary is a disk with its boundary sphere. For $k=0$ this is a point and the empty set. Strict suspension has two objects, only identity endomorphisms and a single forward hom given by the original category. Its outer nerve realizes to unreduced suspension, since any outer string of length at least two contains an identity and is degenerate. Applying this to the globe and its boundary proves the assertion by induction.

Filter $|K_E|$ by the realizations $F_j$ of the strict stages through $j=3$, then put $F_4=|K_E|$ and $F_{-1}=\varnothing$. By the lower-stage comparisons and the definition of $K_E$, the groups $H_q(F_j,F_{j-1};\Z)$ vanish for $q\ne j$ and are free on the $j$-generators for $q=j$. Thus the homology of each stage is computed by the corresponding initial segment of the cellular complex of this filtration. Indeed, the spectral sequence of the filtration has a single nonzero row.

We identify its differential. Use the product orientation of the unit $j$-box in axis order, multiplied by $(-1)^{j(j-1)/2}$. The generating boxes represent the relative basis since a globe has only that one reduced box outside its boundary. In a strict stage $1\leq j\leq3$ the class of any $j$-arrow is the vector of its generator counts. To prove additivity under $\cc i$, take the rectangle with width two in direction $i$ and width one elsewhere. Its two boxes agree on the common face by globularity and the matching $i$-boundary. This gives a relative $(j+1)$-chain in $(F_j,F_{j-1})$. The three faces along $i$ give the two factors minus their composite, up to a common sign. All other faces lie in $F_{j-1}$ by globularity, and identity boxes are degenerate. This proves additivity for every composition.

For the connecting differential on a generating box, only the last axis contributes modulo $F_{j-2}$ when $j\geq2$. The earlier faces have dimension at most $j-2$. The orientation factor cancels the last-axis sign $(-1)^{j-1}$, giving target counts minus source counts, also the usual formula for $j=1$. At $j=4$ we only need additivity on the two $3$-faces. In particular
\begin{align*}
 \partial c_i^\eps&=Q_i^\eps+V_i-A_i,&
 \partial d_i^\eps&=D_i-V_{i-1}-Q_i^\eps\,,\\
 \partial X_i&=c_i^++d_i^+-c_i^--d_i^-\,.
\end{align*}
In a $3$-cycle the coefficients at $A_i$ and $D_i$ force the two signs of each event to have opposite coefficients. The coefficient at $Q_i^+$ then equates the two positive-sign coefficients at $i$. Thus the $\partial X_i$ form an integral basis of $\ker\partial_3$. As the filtration of $F_3$ ends in degree three, $H_3(F_3)\to H_3(F_3,F_2)$ identifies $H_3(F_3)$ with this kernel. The connecting map sends each oriented $4$-globe to the absolute class of its attaching sphere.

Modulo the image of $\partial_3$, eliminate $A_i,D_i$ and identify $Q_i^+=Q_i^-$. These are all the relations, leaving $2r$ single tiles. Their boundaries are independent over $\Z$. First inspect the coefficients of $p,q$ to remove the two poles. The remaining columns are successive differences along the two disjoint chains of edges. Hence $H_2(F_3;\Z)=0$.

By van Kampen and the lower-stage pushouts, the fundamental groupoid of $F_3$ on the three vertices has the generating edges and the $2$-relations. The single tiles identify $a,b,c$, identify all $h_j$, and identify $p,q$ with $ah_0$. The remaining pair relations follow, leaving the groupoid of a tree. Thus $F_3$ is simply connected. Its only nonzero reduced homology occurs in degree three, with basis represented by the attaching spheres just computed. The wedge map is a homology equivalence between simply connected spaces of CW type, hence a homotopy equivalence. Attaching cones to the indicated summands and collapsing those cones gives the asserted models and maps.
\end{proof}

\subsection{Realizing the exceptional attachment}

\begin{proof}[Proof of Theorem~\ref{thm:result}]
Regularity and the assertion on proper subpolygraphs follow from Lemma~\ref{lem:regular} and Section~\ref{sec:push}. Proposition~\ref{prop:source} identifies the exceptional space of arrows. It remains to compute the realization of the last step.

The realization of $(Y,\partial Y)$ is the $4$-cube with its boundary. Realize~\eqref{eq:corner} for $w$ and take the homotopy cofiber of each vertical map. These cofibers agree by the pushout. On the left the boundary of the cube is already present, so collapsing it gives
\begin{equation}\label{eq:shift}
 \HoC(B\theta_{I,E})
   \simeq S^4\wedge\HoC_*\bigl(\D(w)_+\longrightarrow S^0\bigr)
   \simeq S^{r+3}\,.
\end{equation}
Here $+$ adds a disjoint basepoint and the pointed map sends $\D(w)$ to the nonbasepoint. Its cofiber is the unreduced suspension of $\D(w)\simeq S^{r-2}$. Equivalently, the first equivalence in~\eqref{eq:shift} takes the cofiber of the pushout product of the cube boundary inclusion and $\D(w)\to *$.

By Proposition~\ref{cor:types} the source has contractible realization $|K_E|$. Hence $BC_E\simeq S^{r+3}$, with $H_{r+3}(BC_E;\Z)\cong\Z$. This proves the claimed homotopy type of the comparison.
\end{proof}

One can check the shift directly. In the pair $(X,M)$ of Section~\ref{sec:push}, the relative cells have shapes $(1,1,1,k+1)$. They correspond to chains of $k$ nonempty proper subsets of $E$, including the empty chain at $k=0$. Only the inner faces in the last direction survive in the relative differential. Deleting cut $i$ has sign $(-1)^{3+i}=(-1)^{i-1}$ in product orientations. The relative chains in degree $k+4$ are therefore the augmented simplicial chains of $\J(E)$ in degree $k-1$, with homology concentrated in degree $r+3$ on the relative side.

There is a difference of one degree between general targets and spaces in Corollary~\ref{cor:tests}. For a space $Z$ every nonempty fixed-boundary space of $4$-arrows is equivalent to $\Omega^4(Z,z)$ at a suitable basepoint, by choosing a filling. Thus the condition on these spaces is exactly that $Z$ be a $(t+4)$-type. Constant boundaries realize every basepoint. Precomposition is evaluation $\Map(S^{r+3},Z)\to Z$, with fibre $\Omega^{r+3}(Z,z)$. It is an equivalence for all such $Z$ precisely when $t<r-1$. At equality the space $K(\Z,r+3)$ detects the fundamental cohomology class.

\subsection{Higher dimensions}

\begin{corollary}\label{cor:susp}
For every $n\geq4$ and $r\geq3$ there is a finite regular $n$-polygraph for which a single last attachment has groupoidified comparison
\begin{equation*}
                            *\longrightarrow S^{n+r-1}\,.
\end{equation*}
In particular the dimensions of the resulting spheres are unbounded for each fixed $n$.
\end{corollary}
\begin{proof}
Choose any $i\in E$ and suspend the attachment from $E\setminus\{i\}$ to $E$ a total of $n-4$ times. A functor from a strict suspension chooses two objects and a functor into their forward hom. This universal property shifts all generators and their boundaries up one dimension and gives the free category on the suspended presentation. The representing shapes suspend as well. In $\Sigma(x\cc k y)=\Sigma x\cc{k+1}\Sigma y$ the two suspended shapes are glued along their suspended common face, identifying both new endpoints. Suspended face inclusions remain monic. In positive dimensions their intersections consist of those endpoints and the lifts of the old intersections, with $\Sigma\varnothing$ the two endpoints alone. In dimension zero the endpoints are disjoint. This proves regularity.

On classifying spaces each of the three terms of the single-globe span and the strict target undergoes unreduced suspension. Suspension preserves homotopy pushouts. Indeed, write it as the colimit of $*\leftarrow Z\to *$ and interchange the colimits, using that the indexing span has contractible nerve. The new comparison after groupoidification is therefore the suspension of the old one. The result follows from~\eqref{eq:shift}.
\end{proof}

\section{Torsion and subdivisions}\label{sec:forest}

The same cycle can be read in two ways. In a hypergraph, torsion tests two prescribed faces at a time. In a molecule, the flow graph records all the dependencies at once. We compare these tests explicitly.

\subsection{The torsion-free complex}

Form a graded hypergraph $P$ with the generators of $P(r)$ as atoms. For each positive-dimensional atom $x$, let $x^-$ and $x^+$ be the sets of generators of the next lower dimension in its source and target. For a set $M$ of atoms of one dimension, write $M^-$ and $M^+$ for the unions of the inputs and of the outputs, respectively. In Forest's terminology~\cite[§§1.3--1.4]{Forest}, $M$ moves $U$ to $V$ if
\[
 U=(V\cup M^-)\setminus M^+,\qquad V=(U\cup M^+)\setminus M^-.
\]
A set is fork-free if distinct members have disjoint inputs and disjoint outputs, with singletons required in dimension zero. Write $x_k^-,x_k^+$ for the $k$-faces of the atom of $x$, obtained recursively from $\{x\}$ by taking the input or output union on the corresponding side and deleting its intersection with the opposite union on that side.

\begin{proposition}\label{prop:torsion}
The hypergraph $P$ satisfies Forest's axioms \textup{(T0)--(T4)}. Its category of cells is canonically isomorphic to $C_E$, compatibly with restriction to any subset of the $4$-generators.
\end{proposition}
\begin{proof}
Nonemptiness (T0) is immediate. For same-dimensional atoms write $b\preceq c$ for the reflexive transitive closure of the steps from any input $b$ to any output $c$ of a single atom one dimension higher. For sets we use $\preceq$ existentially. Assign ranks in each degree as follows, with the entries on the right corresponding to the atoms on the left.
\[
\begin{array}{ccl}
 0 & (0,1,2) & (0,1,2)\\
 1 & (p,a,b,c,h_j,q) & (-1,0,1,2,j,2r)\\
 2 & (A_i,Q_i^\eps,V_i,D_i) & (0,1,1,2)\\
 3 & (c_i^-,d_i^-,c_i^+,d_i^+) & (0,0,1,1)
\end{array}
\]
Every step strictly increases rank. Hence a cycle of atoms in which each output meets the next input would give a strictly increasing cycle of ranks on the shared faces. This proves (T1).

For relevance (T2), all the faces must be fork-free and at each level both sides must move their common input to their common output. Paths have distinct successive vertices. In a two-tile face, precisely one edge is output by one tile and input to the other. Deleting that edge gives the two outer paths, so the movement equations hold. This proves relevance through dimension three, since the two sides of each event have the same outer paths. In dimension four we have
\[
 (X_i)_3^\eps=\{c_i^\eps,d_i^\eps\},\quad
 (X_i)_2^-=\{V_{i-1},A_i\},\quad (X_i)_2^+=\{D_i,V_i\}.
\]
The two events have disjoint inputs and disjoint outputs. Their input and output unions intersect just in $Q_i^\eps$, and deleting this tile gives exactly the displayed $2$-faces. The two faces have the same outer paths by~\eqref{eq:block}. This checks all remaining movements.

We use the sufficient conditions (T3$'$) and (T4$'$) of~\cite[Propositions 1.7.1 and 1.7.2]{Forest}. For (T3$'$) we need $x_k^+\not\preceq x_k^-$ for $0<k<\dim x$. In degree one each sector advances along one arm, starts at $p$ or ends at $q$. Thus all output ranks exceed all input ranks. The same separation holds in degrees two and three except at the $2$-faces of $X_i$. There the only tie is between $V_i$ and $V_{i-1}$, which are distinct and cannot be related at equal rank.

For (T4$'$) take $0<n<\min(\dim x,\dim y)$. We show that
\[
 x_{n-1}^+\preceq y_{n-1}^-\qquad\text{and}\qquad
 y_{n-1}^+\preceq x_{n-1}^-
\]
cannot both hold, even without assuming $x_n^+\cap y_n^-=\varnothing$. For $n=1,2$ each output rank exceeds every input rank of the same atom, using the endpoints in degree zero. The two inequalities would give a strictly increasing cycle of ranks. For $n=3$ we must have $x=X_i$ and $y=X_j$. The first relation requires $V_i=V_{j-1}$ and the second requires $V_j=V_{i-1}$. Together these imply $r\mid 2$, which is impossible.

Finally, the free extension theorem~\cite[Theorem 2.4.1]{Forest} identifies the cell category one dimension at a time. Its attaching arrows are the indicated paths, tiles and pairs of tiles, and the two events in each $3$-face of $X_i$ compose in the order~\eqref{eq:block}. Indeed their composite with the displayed contexts has exactly the successive faces just calculated. This identifies the attaching data with those of $P(r)$. Omitting any $X_i$ preserves the verifications and the identification.
\end{proof}

For precision, the movement convention in~\cite[Definition 1.3]{Campion} gives the same cells here. The two difference equations there read
\[
 M^-\setminus M^+=U\setminus V,\qquad M^+\setminus M^-=V\setminus U .
\]
To recover Forest's equations one must exclude an element of $M^-\cap M^+$ lying in $U\cap V$. Induct on the dimension of $M$, so the lower cells already agree. In degree one a nonempty set of edges has an initial vertex by acyclicity, forcing the singleton endpoints to differ. In degree two an internal edge belongs to an arm. Trace its producing tile backwards on that arm until reaching an input in $M^-\setminus M^+$, either $p$ or an earlier edge of the same arm. The path $U$ contains that input and cannot contain the internal edge as well. In degree three the only internal tiles are $Q_i^\eps$ and $V_i$, produced by $c_i^\eps$. Its input $A_i$ belongs to $U$, excluding either tile from this tiling. In degree four the two unions are disjoint.

\begin{corollary}\label{cor:torsion}
The top-dimensional strict pushout of a finite torsion-free complex need not be a pushout in flagged or complete $(\infty,4)$-categories.
\end{corollary}
\begin{proof}
For $P$ the comparison after completion is $\theta_{\varnothing,E}$ by Proposition~\ref{prop:torsion}. Its groupoidification is $*\to S^{r+3}$ by Theorem~\ref{thm:result}. A flagged pushout would remain a pushout after completion.
\end{proof}

This is the pushout of~\cite[Theorem 5.11]{Campion} with $n=N=4$. The issue can be seen before taking any homotopy colimit. Use the notation of~\cite[Definitions 1.3 and 1.11]{Campion} with $\mu=w$, writing $\mu_k$ for the set on its positive $k$-face. The preorder $\mathrm{At}_4(\mu)$ is discrete. On $\mu_3$ the generating relations for $\mathrm{At}_3(\mu)$ give
\[
             c_i^+\sim d_i^+,\qquad c_i^+\leq d_{i+1}^+ .
\]
The first relation comes from the common atom $X_i$ and the second from $V_i$. In the generated preorder all elements are therefore equivalent. In particular, taking only the pairs as equivalence classes would be incompatible with transitivity. The two preorders above degree two are equivalence relations, yet
\[
      (X_i)_2^+=\{D_i,V_i\}\not\subseteq \mu_2=\{D_j:j\in E\}.
\]
This contradicts the inclusion in~\cite[Lemma 4.13(3)]{Campion} for $k=2$. Already the union of the positive $2$-faces of $c_i^+$ and $d_i^+$ contains $Q_i^+$, which is internal to their composite. Pairwise exposure permits the interchanges of Proposition~\ref{prop:normal} but gives no simultaneous decomposition into the $r$ blocks.

\subsection{The subdivision poset of the molecule}\label{sec:theta}

Let $U=\Phi(\widehat w)$ be the oriented graded poset of the occurrence polyplex, a molecule by~\cite[Proposition 1.63]{Chanavat}. Its maximal elements are the $X_i$. Distinct ones have no common $3$-face, and consecutive ones meet in dimension two at $V_i$. Thus the frame dimension is two. The maximal $2$-flow graph contains $X_i\to X_{i+1}$ for every $i$, since $V_i$ is an output of $X_i$ and an input of $X_{i+1}$ in dimension two. Hence $U$ fails frame-acyclicity~\cite[§§2.7--2.8 and 2.14--2.15]{Chanavat}.

\begin{proposition}\label{prop:theta}
The strict category $\mathrm{Mol}/U$ of pasting diagrams in $U$ is free on $P(r)$. The poset $\mathrm{Sd}\,U$ of proper $\Theta$-subdivisions of~\cite[Definition 2.40]{Chanavat} is isomorphic to $\R^\circ(w)$. In particular $|N\mathrm{Sd}\,U|$ is homeomorphic to $S^{r-2}$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:shape} the occurrence labels identify $\widehat w$ with $P(r)$. The principal closed subsets of $U$ are the shapes of the generating plexes with precisely their face inclusions. Gluing these subsets recovers $U$, so the extension on polygraphs in~\cite[§1.65]{Chanavat} gives the same directed complex. Sending each generator to its atomic diagram defines
\[
                       C_E\longrightarrow\mathrm{Mol}/U .
\]
It sends $w$ to $\mathrm{id}_U$ since $\Phi$ preserves boundary and pasting~\cite[Corollary 1.64]{Chanavat}. The comparison is an isomorphism through dimension three by~\cite[Theorem 1.66]{Chanavat}, applied to the $3$-skeleton. Every pasting diagram in $U$ decomposes into atomic diagrams by decomposing its domain molecule~\cite[Remark 1.27]{Chanavat}. At each nontrivial composition the common face has dimension at most three, so the factors lift with matching boundaries. This proves surjectivity. Proposition~\ref{prop:normal} gives at most one $4$-arrow per parallel pair, hence injectivity.

A subdivision is a nondegenerate active functor from a theta shape. Activity now means that the total is $w$, and nondegeneracy means that the dimensions of all atoms are preserved~\cite[§§1.37--1.38 and Lemma 2.34]{Chanavat}. Read the canonical layers of the shape successively at $k=0,1,2$ as long as each preceding decomposition has just one layer~\cite[Example 2.24 and §2.26]{Chanavat}. If at some step there were several layers, each would contain an atom of dimension greater than $k$. The image of the total of each layer still has dimension greater than $k$ by additivity of generator counts in the highest dimension. The resulting $\cc k$-decomposition of $w$ would give a reduced rectangle of width greater than one on that axis and width one elsewhere. This contradicts $B_0=B_1=B_2=*$ in Lemma~\ref{lem:bad}.

It follows that the shape is $\Sigma^3[m]$ for some $m\geq1$. Its successive $3$-faces record a chain
\[
                   \varnothing=S_0\subsetneq S_1\subsetneq\cdots
                                 \subsetneq S_m=E
\]
of changes already made. Conversely such a chain gives the required functor by Proposition~\ref{prop:normal}. Every step changes a nonempty set of signs and the lower faces have their prescribed dimensions. A map over $U$ fixes the two distinct faces at each of dimensions zero, one and two. It is therefore specified by a monotone map of the remaining ordinals. The strict chain of labels forces this map to be injective and to preserve endpoints. Conversely every deletion of intermediate cuts gives such a map. Removing $m=1$ leaves exactly the nonempty face poset of $\J(E)$, as in Proposition~\ref{prop:join}.
\end{proof}

This also computes the poset $\mathrm{Sd}(w)$ of theta subcategories containing $w$, with the least one deleted, in~\cite[Definition 4.1]{Campion}. Indeed, $w$ has full support. In such a subcategory the object string has endpoints $0,2$ and no intermediate object since it contains the single edge $p$. In the forward hom the string runs from $p$ to $q$, the extreme paths. At the next level its endpoints are the all-$A$ and all-$D$ tilings, again the two extremes. An intermediate object in either string would decompose $w$ along axis one or two, respectively, by the wreath product description of theta shapes. The remaining ordinal is exactly a chain of sign sets with both endpoints. Conversely each such chain embeds as a theta subcategory by Proposition~\ref{prop:normal}. Inclusion is refinement. Thus the noncontractible sphere also occurs in the formulation of~\cite[Theorem 4.21]{Campion}.

The example in~\cite[Comments 2.53 and 3.20]{Chanavat} has a disconnected subdivision space and a category of pasting diagrams that is not free. Proposition~\ref{prop:theta} exhibits all positive-dimensional spheres while retaining freeness. The identification with rectangles here depends on the absence of lower cuts of $w$.

\appendix
\section{A four-entry calculation for the six positions}\label{sec:euler}

Here is a direct check of the failure of a single attachment, using only the normal forms in Section~\ref{sec:normal}. Take $r=3$, $J_-=\{0,1\}$ and $J_+=E$. Write $\Delta$ for the value at $J_+$ minus the value at $J_-$ and abbreviate $\chi(BC)$ to $\chi(C)$.

For a finite strict category directed at every level, order the objects compatibly with the arrows and put $Z_{xy}=\chi(C(x,y))$. Then
\begin{equation}\label{eq:euler}
                  \chi(C)=\one^t Z^{-1}\one\,,
\end{equation}
where $\one$ now denotes the column of ones. Indeed, after realization in the inner directions each nondegenerate outer string contributes the product of the Euler characteristics of its successive homs, with sign given by the length. Summation gives the finite geometric series for $(1+(Z-1))^{-1}$. The same argument applies recursively, ending with cardinalities. Finiteness and directedness here follow from Proposition~\ref{prop:normal}.

Only the hom from $0$ to $2$ can change, since $X_2$ uses the merge $V_1$. For this hom the objects indexing $Z$ are
\begin{equation*}
                    p,ad,ae,af,bd,be,bf,cd,ce,cf,q\,.
\end{equation*}
An affected interval must contain $V_1,Q_2,V_2$, so it ends at $q$ and begins at $x=p,ad,bd$ or $cd$. For each such interval let $M$ be the matrix on its tilings, one level further in. Its entry at $u\leq v$ is the Euler characteristic of the product in Proposition~\ref{prop:normal}. Thus $M^+$ is the zeta matrix of the tiling order. In $M^-$ the entries for pairs jumping at $2$ change from one to two.

Each of the four orders has a least tiling $m$ containing $A_2$. Let $B$ be the upper set of tilings containing $D_2$. Then $e_m^tM^-=\one^t+\one_B^t$. The rows in $B$ have no entries outside $B$, and on $B$ the matrix is its ordinary zeta matrix. Multiplying by $(M^-)^{-1}\one$ gives
\begin{equation*}
            Z^-_{xq}=1-\chi(B),\qquad Z^+_{xq}=1,\qquad \Delta Z_{xq}=\chi(B)\,.
\end{equation*}
The following table omits unclaimed $V$'s. In the third row $V_0$ is absent and $V_1$ is claimed by $D_2$, leaving just the two signs at $Q_1$.
\begin{center}
\begin{tabular}{@{}cclc@{}}
\toprule
$x$ & $m$ & Upper set $B$ & $\Delta Z_{xq}$\\
\midrule
$p$ & $A_0A_1A_2$ & Greatest element $D_0D_1D_2$ & 1\\
$ad$ & $A_1A_2$ & Greatest element $D_1D_2$ & 1\\
$bd$ & $A_1A_2$ & Isolated points $Q_1^-D_2,Q_1^+D_2$ & 2\\
$cd$ & $A_2$ & Single point $D_2$ & 1\\
\bottomrule
\end{tabular}
\end{center}

Let $\lambda^t=\one^t Z^{-1}$. The predecessors of the four paths above lie on the same list. The common principal matrix there and the corresponding entries of $\lambda$ are
\begin{equation*}
 \begin{pmatrix}
 1&2&1&0\\ 0&1&1&1\\0&0&1&2\\0&0&0&1
 \end{pmatrix},
 \qquad (\lambda_p,\lambda_{ad},\lambda_{bd},\lambda_{cd})=(1,-1,1,0)\,.
\end{equation*}
For the zero at $(p,cd)$ the tilings have forms $(A_0,\pm),(\pm,\pm),(\pm,D_1)$. There are eight elements, twelve strict pairs and four strict triples, giving $8-12+4=0$. Each entry two counts two isolated signs. The other off-diagonal nonzero entries come from orders with a least or greatest element.

Only the last column changes. The last equation of $\lambda^tZ=\one^t$ gives $\Delta\lambda_q=-(1-1+2+0)=-2$, and every other weight is unchanged. By~\eqref{eq:euler} this is the change of $\chi(C_J(0,2))$. At the object level this hom has coefficient $-1$, so
\begin{equation}\label{eq:delta}
                  \chi(C_{J_+})-\chi(C_{J_-})=2\,.
\end{equation}
A homotopy pushout along $\partial G_4\to G_4$ would add $\chi(D^4)-\chi(S^3)=1$ after groupoidification.

\Needspace{17\baselineskip}
\paragraph{Finite verification.}
Both scripts use only the standard library of Python~3.10 or later. For the six positions \texttt{anc/six\_euler.py} enumerates rewriting histories from the displayed boundaries, checks connectivity by adjacent exchanges and checks the simultaneous exposure of any two available changes. It counts reachable pairs of histories using the commutation of changes. A string of digits in the table denotes a subset.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$J$ & $\varnothing$ & $0$ & $1$ & $2$ & $01$ & $02$ & $12$ & $012$\\
\midrule
Nonidentity $4$-arrows &0&97&86&86&191&191&181&295\\
$\chi(C_J(0,2))$ &4&3&3&3&2&2&2&0\\
$\chi(C_J)$ &$-2$&$-1$&$-1$&$-1$&0&0&0&2\\
\bottomrule
\end{tabular}
\end{center}
A second calculation assumes the normal forms. For each comparable pair of tilings it uses the entry $\prod_i x_i$ over the jumps, with $x_i=1$ for $i\in J$ and $x_i=2$ otherwise. Each coordinate can jump at most once along a chain, so the inverse matrix has multilinear entries. Evaluating the resulting polynomials checks~\eqref{eq:general-euler} for all $120$ choices of $(r,J)$ with $3\leq r\leq6$.

Independently, \texttt{anc/forest\_cells.py} enumerates the cells for $r=3$ directly from the movement equations of Section~\ref{sec:forest}. For each fork-free top set and each possible source it computes the target, checks the reverse equation and tests that the target is a parallel cell. It checks (T0)--(T4) and finds $3,20,296,1442,1737$ cells in degrees zero through four, including identities. Applying~\eqref{eq:euler} to these cells gives the same first and last data rows without using the normal forms. The proofs are independent of the computations.

\printbibliography

@misc{BSP,
  author = {Barwick, Clark and Schommer-Pries, Christopher},
  title = {On the unicity of the theory of higher categories},
  year = {2011}, eprinttype = {arxiv}, eprint = {1112.0040v6}
}

@misc{Campion,
  author = {Campion, Timothy},
  title = {An $(\infty,n)$-categorical pasting theorem},
  year = {2023}, eprinttype = {arxiv}, eprint = {2311.00200v1}
}

@misc{Chanavat,
  author = {Chanavat, Clémence},
  title = {A strengthened $(\infty,n)$-categorical pasting theorem},
  year = {2026}, eprinttype = {arxiv}, eprint = {2603.22242v2}
}

@misc{Henry,
  author = {Henry, Simon},
  title = {Regular polygraphs and the {Simpson} conjecture},
  year = {2018}, eprinttype = {arxiv}, eprint = {1807.02627v1}
}

@misc{Sun,
  author = {Sun, Zhenyu},
  title = {Counterexamples to homotopical pasting for positive polygraphs},
  year = {2026},
  howpublished = {\href{https://hexagonmath.org/2612.02211}{Hexagon~2612.02211}},
  note = {\href{https://aixiv.online/abs/2612.04961}{aiXiv:2612.04961v1}}
}

@article{Forest,
  author = {Forest, Simon},
  title = {Unifying notions of pasting diagrams},
  journaltitle = {Higher Structures}, volume = {6}, number = {1}, pages = {1--79},
  year = {2022}, eprinttype = {arxiv}, eprint = {1903.00282v3}
}
\end{document}